\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[letterpaper,left=0.95in,right=0.95in,top=0.98in,bottom=0.94in,headheight=14pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{fancyhdr}
\definecolor{deep}{HTML}{172E43}
\definecolor{accent}{HTML}{006C65}
\definecolor{pale}{HTML}{EDF6F4}
\definecolor{muted}{HTML}{465F70}
\usepackage[colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,pdftitle={A sharp entropy threshold for one-sided shift embeddings},pdfauthor={Sachit Hegde}]{hyperref}
\newcommand{\heading}[1]{\par\vspace{3pt}{\sffamily\bfseries\color{deep}\fontsize{20}{23}\selectfont #1\par}\vspace{3pt}}
\newcommand{\sub}[1]{\par\vspace{3pt}{\sffamily\bfseries\large\color{accent}#1\par}\nobreak}
\newcommand{\lead}[1]{{\sffamily\bfseries\color{deep}#1}\enspace}
\newcommand{\panel}[1]{\par\vspace{1pt}{\setlength{\fboxsep}{10pt}\noindent\colorbox{pale}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}#1\end{minipage}}}\par\vspace{1pt}}
\newcommand{\source}[2]{\par\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{\sffamily\bfseries\color{accent}[#1]}#2\par}
\begin{document}
\raggedbottom
\setlength{\abovedisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}

\newcommand{\LL}{\mathcal L}
\newcommand{\enc}{\Phi}
\newcommand{\fin}{\hfill$\square$}
\newcommand{\mA}{\mathsf A}
\newcommand{\mB}{\mathsf B}
\newcommand{\V}{\mathcal V}
\newcommand{\calP}{\mathcal P}
\pagenumbering{roman}
\vspace*{10pt}
{\sffamily\bfseries\fontsize{25}{28}\selectfont\color{deep}A sharp entropy threshold for\\one-sided shift embeddings\par}
\vspace{5pt}
{\sffamily\large\color{accent}Sachit Hegde\par}
\vspace{3pt}
{\sffamily\small\color{muted}4 January 2027\hspace{1em}/\hspace{1em}Version 2\par}

\sub{Abstract}
Let $X$ be a one-sided subshift with at most $d$ preimages per point, where $2\le d\le N\le 2d-1$. Suppose that for each $n$ the full one-sided $N$-shift has at least as many orbits of length $n$ as $X$. We prove that $X$ embeds into this full shift whenever
\[
                   h(X)<\tfrac12\log\!\big(d(N+1-d)\big).
\]
At equality we construct transitive shifts of finite type requiring exactly $N+1$ symbols. For $N<2d-1$, mixing examples approach the same threshold from above. In particular, an eight-phase example of entropy $\tfrac12\log 2$ satisfies the binary predecessor and periodic-orbit tests but requires three symbols. This gives a negative answer to Boyle's binary question even with the periodic-orbit test added.

For $0\le h<\log d$, among shifts of entropy $h$ passing the predecessor and periodic-orbit tests for the full $d$-shift, the largest possible minimum embedding alphabet has size $d+\lfloor e^{2h}/d\rfloor$. We construct a shift attaining this maximum for every such $h$.

\sub{Relation to earlier work}
For two-sided shifts, Krieger's embedding theorem [3, Theorem 3] relates embeddings into a mixing shift of finite type to entropy and periodic orbits. With one-sided sequences, points with a common future must also be distinguished at the symbol just before their common tail. Boyle [4] discussed constraints from successive preimages and later [1, Section~20] asked how much information about preimages suffices. The binary formulation in [2, item~6] makes the intended direction explicit.

The proof uses two orderings of the edges entering a vertex. If two such orderings give the same output on a long stretch despite being opposite at every site, a product of two positive weights must decrease past its possible range. This lets the decoder recognize a marker in the output of a one-sided code.

\sub{Formalization and disclosure}
Lean 4.37.1 verifies both theorems and the extremal formula, including attainment at every prescribed entropy $0\le h<\log d$. Section~9 lists the verified statements.

At the named contributor's request, OpenAI ChatGPT (Codex, GPT-6) and additional AI agents selected the question, searched the literature, developed the arguments, wrote the manuscript and Lean sources, and performed internal checks. No independent human peer review or claim of priority is implied.

\vfill
{\small\color{muted}MSC 2020\quad 37B10, 37B40\hfill Keywords\quad Symbolic dynamics, entropy, embeddings.}
\clearpage
\pagenumbering{arabic}
\heading{1\quad The binary obstruction}
Write $\Sigma_m=\{1,\ldots,m\}^{\mathbb N_0}$ with the product topology and let $\sigma$ delete the first symbol. A one-sided subshift $X$ is a nonempty closed forward invariant set over a finite discrete alphabet. An embedding is a continuous injection commuting with $\sigma$. Its inverse on the image is continuous by compactness. Let $P_n(X)$ count points of \emph{least} period $n$, so that $P_n(X)/n$ counts orbits. Write $\LL_n(X)$ for the length-$n$ words of $X$. We use natural logarithms and
\[
 h(X)=\lim_{n\to\infty}\frac{\log|\LL_n(X)|}{n}
     =\inf_{n\ge 1}\frac{\log|\LL_n(X)|}{n},
\]
where the equality follows by subadditivity.

\lead{The question.} Boyle [1, Question 20.2] asks about embedding $X$ in the full $d$-shift when $h(X)<\log d$ and each point has at most $d$ preimages. The final sentence of the linked version interchanges source and target. We follow the binary formulation in [2]. Without the periodic condition, three fixed points already preclude a binary embedding. We impose \emph{all} the periodic inequalities. Our result gives a uniform threshold for full targets. The classification for general mixing targets in [1, Problem 20.1] is a separate question.

\panel{\lead{Theorem 1.} There is an onto one-sided shift of finite type with at most two preimages per point, entropy $\tfrac12\log 2$ and $P_n(X)\le P_n(\Sigma_2)$ for every $n\ge1$, whose minimum embedding alphabet has size three.}

\sub{Proof}
Identify the binary alphabet with $\{0,1\}$. Take eight phases $0,\ldots,7$ advancing by one modulo eight. At each even phase record an arbitrary bit and at each odd phase record only zero. A symbol records both the phase and its digit. A tail starting at an odd phase has two predecessors. A tail starting at an even phase has one. The entropy is $\tfrac12\log 2$.

Suppose $\enc$ embeds this shift into $\Sigma_2$. All predecessors of any tail $x$ have images with the same suffix $\enc(x)$. Distinct predecessors must therefore have different first output bits. In particular, at a tail with two predecessors, \emph{both bits are available}.

Start with two tails of opposite phase parity. Prepend one symbol to each so that their first output bits agree. Their new phases still have opposite parity. Repeating $n$ times gives a pair whose images agree in the first $n$ positions. By compactness a subsequence of these pairs converges. Opposite parity persists in the limit, but continuity makes the two images identical. This contradicts injectivity.

\lead{Periodic points.} Only multiples of eight occur. For $8\mid n$, there are $8\cdot2^{n/2}$ points fixed by $\sigma^n$. The binary full shift has
\[
 P_n(\Sigma_2)\ge 2^n-\sum_{j=1}^{\lfloor n/2\rfloor}2^j>8\cdot2^{n/2}\qquad (8\mid n).
\]

\lead{Three symbols suffice.} Emit $2$ at phase seven, and the input digit otherwise. The first occurrence of $2$ gives the initial phase. Thereafter each phase is known, and the omitted digit at phase seven is forced to be zero. The code is continuous and commutes with the shift.\fin

The obstruction uses only compactness, a continuous two-coloring that flips at each step, and the stated lower bounds on the numbers of predecessors in the two colors. It applies to arbitrary compact systems with those properties.

\clearpage
\heading{2\quad The sharp threshold}
\panel{\lead{Theorem 2.} Let $2\le d\le N\le2d-1$. Suppose every point of $X$ has at most $d$ preimages and $P_n(X)\le P_n(\Sigma_N)$ for every $n\ge1$. If
\[
                   h(X)<\tfrac12\log\!\big(d(N+1-d)\big),
\]
then $X$ embeds in $\Sigma_N$. At equality, for every such pair $(d,N)$ there are transitive shifts of finite type obeying the same counts that require $N+1$ symbols. If $N<2d-1$, there are mixing shifts of finite type with the same obstruction, passing even the $d$-symbol periodic test, at entropies arbitrarily close to the threshold from above.}
\sub{Sharpness}

Put $q=N+1-d$ and $\mu=\sqrt{dq}$. For a large even $L$, form a directed graph with phases $0,\ldots,L-1$. Each even phase has $d$ vertices and each odd phase $q$. Join every vertex to every vertex of the next phase, cyclically. The infinite vertex paths form a transitive shift of finite type $Y_L$ with entropy $\log\mu$, since every two successive phases contribute $dq$ choices. All indegrees are at most $d$.

\sub{Why $N$ symbols fail}
For tails of opposite parity the sets of first output letters available from predecessors must have sizes $d$ and $q$ under any embedding. In $N=d+q-1$ letters these sets intersect. The backward construction and compactness argument of Section 1 apply without change.

\sub{A mixing variant}
Suppose $q<d$. Add one vertex $w$. From each vertex of phase $L-1$, allow a visit to $w$ followed by any vertex of phase zero. Retain all the old edges. The indegree of $w$ is $q$ and each phase-zero vertex now has indegree $q+1\le d$. All other indegrees are unchanged. The subsystem omitting $w$ still forces at least $N+1$ symbols.

The new graph is strongly connected. From any chosen vertex in the last phase there are return paths of lengths $L$ and $L+1$. Every sufficiently large integer is a nonnegative combination of these two lengths. Inserting such returns between fixed connecting paths allows a given finite prefix to be followed by any specified infinite tail at every sufficiently late time. Thus the shift is mixing.

\sub{An explicit code in $N+1$ letters}
Number the vertices of each ordinary phase starting at 1. Emit the vertex number except at phase $L-1$, where we add $d$ to it. Emit 1 at $w$ when present. Call the $q$ outputs greater than $d$ markers.

At every site the distance to the first marker at or after that site is precisely $L-1-j$ for ordinary phase $j$, and $L$ for $w$. Thus the distance and the current letter recover the entire vertex. This one-symbol code embeds both examples into $\Sigma_{d+q}$. It remains to check their entropy and periodic counts.

\clearpage
\heading{3\quad Counting and the proof strategy}
\sub{Entropy and periodic counts in the examples}

For a vertex let $i$ be the distance to the next marker, including a possible marker at the current site. Write $c_i$ for the number of vertices at distance $i$. For $0\le i<L$ it is $q$ at even $i$ and $d$ at odd $i$. Write $\delta=1$ when $w$ is present and $\delta=0$ otherwise. Only in the first case do we also use $i=L$, with $c_L=1$.

Let $\lambda>0$ be the unique solution of
\[
 \lambda^L=(dq)^{L/2}(1+\delta/\lambda).
\]
For the original graph $\lambda=\mu$. With the extra vertex, $\lambda>\mu$ and $\lambda\to\mu$ as even $L\to\infty$, since at any fixed $t>\mu$ we eventually have $(t/\mu)^L>1+1/t$.

Assign weight $f_0=1$ and $f_i=c_{i-1}f_{i-1}/\lambda$ to each vertex of distance $i>0$. The sum of successor weights is $\lambda f_i$ by construction for $i>0$, and at zero by the displayed equation. If $A$ is the adjacency matrix, $A^n f=\lambda^n f$. Comparing with the minimum and maximum weights bounds the number of paths of $n$ edges above and below by positive constants times $\lambda^n$. Hence the entropy is $\log\lambda$.

Fix $\mu<t<N$, taking $t<d$ when $q<d$. For large $L$ we have $\lambda<t$. There are no closed walks of length $0<n<L$. For $n\ge L$ either example $Z$ satisfies
\[
 P_n(Z)\le\operatorname{tr}(A^n)\le \big(L(d+q)/2+1\big)t^n,
 \qquad P_n(\Sigma_N)\ge N^n-\sum_{j=1}^{\lfloor n/2\rfloor}N^j .
\]
Indeed $(A^n)_{ii}\le\lambda^n$ by positivity. Uniformly for $n\ge L$, the two bounds lie on opposite sides of $N^n/2$ for large $L$, as $L(t/N)^L\to0$. If $q<d$, the argument also works with $d$ in place of $N$.\fin

\sub{Why the same number appears in the upper bound}
In the example, two states with $d$ and $q=N+1-d$ possible predecessors force a common output. Their combined number of predecessor pairs is $dq$. In the converse direction, the product of the two ranks of any pair forced to agree by opposite orderings is at least $dq$. An entropy bound below $\tfrac12\log(dq)$ makes such agreement impossible on sufficiently long intervals.

We first order the possible predecessor letters using weights computed from finitely many future symbols. We then select widely spaced times. Before each such time the encoder sends a pattern identifying the time and a description of its input state. Locating these patterns lets us decode backwards without access to a past at the encoder. A separate rule handles stretches that resemble short periodic orbits. The key point is to prevent those stretches from imitating the pattern.

\lead{Notation.} We write $x[i,j)$ for the symbols from position $i$ through $j-1$. A predecessor of $x$ is a point $ax\in X$.

\clearpage
\heading{4\quad Two ways to label predecessors}
We prove the embedding assertion. Assume the hypotheses on $X$ of Theorem 2 and set
\[
 q=N+1-d,\qquad e^{h(X)}<\lambda<\sqrt{dq}.
\]
The idea is to order the possible predecessors of each tail. We usually encode a predecessor by its rank. At selected positions we reverse the numbering. The entropy bound will make long stretches of these two choices distinguishable using only the output. This gives us a way to indicate where to begin decoding.

\sub{Weights from finite words}
For a tail $x\in X$ let $I_m(x)$ consist of the letters $a$ such that $ax[0,m)$ appears in $X$. For some $m$, every $I_m(x)$ has size at most $d$. Otherwise we can take arbitrarily long witnesses with the same $d+1$ candidate letters. A convergent subsequence of their tails gives a point having all these predecessors, by closedness.

Choose $k\ge1$ with $|\LL_k(X)|<\lambda^k$. For any sequence $z$ over the alphabet and $0\le j\le k$, put
\[
 c_j(z)=\#\{u\in\LL_k(X): u[j,k)=z[0,k-j)\},\qquad
 f(z)=\sum_{j=0}^{k-1}c_j(z)\lambda^{-j}.
\]
For $x\in X$, $c_0(x)=1$, $c_k(x)=|\LL_k(X)|$ and $f(x)\ge1$. For $j<k$, the words counted by $c_j(ax)$ as $a$ varies are disjoint subsets of those counted by $c_{j+1}(x)$, distinguished by their $j$th letter. Thus
\[
 \sum_{a\in I_m(x)}f(ax)\le\lambda\big(f(x)-1+\lambda^{-k}|\LL_k(X)|\big)\le\lambda f(x).
\]
Set $M=m+k$. The state $v=x[0,M)$ determines the candidates and all their weights. Order them by decreasing $f(ax)$, breaking ties once and for all. For an actual predecessor $ax$ of rank $r$ this gives $r f(ax)\le\lambda f(x)$. Even a candidate that fails to extend to an actual predecessor causes no problem in this inequality.

\sub{Separation of opposite choices}
Label the transition from $u=(ax)[0,M)$ to $v$ by $r$ in mode $\mA$ and $N+1-r$ in mode $\mB$. Given $v$, either mode distinguishes all actual incoming letters. Write $f(v)=f(x)$, well defined since $M\ge k$. For a word $s$ of modes, let $\mathcal W(s)$ be the corresponding output words along inputs in $X$. If two edges in opposite modes have the same label $i$, their ranks are $i$ and $N+1-i$. Both are at most $d$, so $q\le i\le d$ and $i(N+1-i)\ge dq$. Consequently, for two paths with equal outputs and opposite modes at a step,
\[
 f(u)f(u')\le \theta f(v)f(v'),\qquad \theta=\lambda^2/(dq)<1 .
\]
Choose $D\ge1$ with $\theta^D(\max f)^2<(\min f)^2$. Iterating backwards proves the following separation rule.

\lead{Separation rule.} If two mode words are opposite at every position of any $D$ consecutive sites, their output languages are disjoint. The modes may exchange roles within the interval. In particular $\mathcal W(\mA^D)\cap\mathcal W(\mB^D)=\varnothing$.
\newpage
\heading{5\quad Periodic outputs and a marker pattern}
\sub{Reserving output orbits}
Fix $x^*\in X$ and let $F$ be its first $D$ labels in mode $\mA$. We claim that there is a constant $K$ such that for \emph{every} cutoff $B$, the points
\[
          \calP=\{x\in X:\sigma^n x=x\text{ for some }1\le n<B\}
\]
admit an equivariant injection $p\mapsto y(p)$ into target points of matching least period. Each assigned output either has period at most $K$ or has a copy of $F$ starting within $K$ positions of every site, looking forward.

Indeed $e^{h(X)}<\sqrt{dq}<N$. Choose an integer $s>D$ with
\[
                  N^{1-D/s}>\max\{e^{h(X)},\sqrt N\}.
\]
For large $n$, prescribe $F$ at starts $0,s,\ldots,(\lfloor n/s\rfloor-1)s$ in a cyclic word of length $n$. These intervals are disjoint. At least $N^{n(1-D/s)}$ words result, of which at most $\sum_{j=1}^{\lfloor n/2\rfloor}N^j$ have smaller period. Their difference exceeds $|\LL_n(X)|$ for all sufficiently large $n$. The gaps between consecutive prescribed starts, including the last gap, are less than $2s$.

Take the rotation closure of the surviving words. The gap property persists and dividing the size of this closure by $n$ gives at least $P_n(X)/n$ distinct orbits. Choose $K\ge 2s$ above the cutoff for this estimate. For $n\le K$ the assumed periodic inequalities give enough orbits. Pair orbits of each length and extend the pairing of one point per orbit by the shift. This proves the claim.

\sub{A state and an alignment test}
Let $\V$ consist of all length-$M$ strings on the input alphabet. Construct a word $T(v)$ of modes for $v\in\V$. First concatenate, for $k=1,\ldots,D$, the length-$(D+k)$ prefixes of $(\mB^k\mA^k)^\infty$. Then append one length-$D$ cell for each state in a fixed order. Use $\mB^D$ for $v$ and $\mA^D$ for all the others. Write $E=|T(v)|$.

At equal offsets distinct states give opposite modes throughout one cell. At any displacement $0<k<D$ the two copies of the prefix for $k$ give $D$ consecutive opposite modes in their overlap. Both properties persist when both words are read backwards.

Choose integers $J>K+2D$, $G>8J+E$, $B=2G$ and $H>B^2+2B+M$. With $\overleftarrow{T(v)}$ denoting reversal, use the length-$B$ block
\[
        \mA^{G-3J-E}\ \overleftarrow{T(v)}\
        \underbrace{\mB^J\,\mA^J\,\mB^J}_{\text{central runs}}\ \mA^G.
\]
The \emph{body} consists of the reversed word and the three central runs. The two outer $\mA$ runs are guards. Fix the periodic assignment for this $B$.
\newpage
\heading{6\quad An encoder using only the future}
\sub{Selecting times}
A one-sided version of the marker argument [3, Lemma~2] selects times called \emph{triggers}, separated by at least $B$. The decision at $t$ uses a bounded window starting at $t$. If the triggers are finite in number, the input is eventually periodic of period less than $B$. Points in $\calP$ have no triggers.

To see this, list all words of length $B^2+B$ whose two occurrences in any sequence must start at least $B$ apart. Equivalently, no shift $p$ with $0<p<B$ makes the word agree with itself on the overlap. Start with the rule that never marks. For each successive word $w$ replace the old rule by the following one. Mark $t$ if either
\begin{itemize}
\setlength\itemsep{1pt}
\item the old rule marked $t+B$, or
\item $w$ begins at $t+B$ and the old rule marked no site of $[t,t+2B]$.
\end{itemize}
Each step uses a bounded future window. Old marks moved back by $B$ stay separated. Starts of the new word are separated by its defining property, and the exclusion interval prevents conflicts between the two types.

If the new marks stop, the old ones must also stop. Every sufficiently late occurrence of the current word would then produce a new mark, so there are none. Induction shows that no listed word occurs sufficiently late. Each late window therefore has a period less than $B$. Two consecutive windows overlap in at least $B^2$ sites, so their periodic continuations coincide. Indeed the product of their periods is a common period. This proves eventual periodicity. On a point of $\calP$ the list never applies.

\sub{The local code}
Write $v_i=x[i,i+M)$. A trigger at $t$ places the block for $v_t$ on $[t-B,t)$, ignoring negative positions. Blocks are disjoint, and their defining data lie strictly in the future of each site they cover.

\lead{Near a trigger.} If some trigger lies in $(i,i+H]$, encode $x_i$ by the mode specified in its block, or in mode $\mA$ if outside every block. All block sites use this rule.

\lead{Away from triggers.} Otherwise use mode $\mA$, with one possible permutation of its output letters. Look for $p\in\calP$ with $x[i+1,i+H+1)=p[1,H+1)$. Such $p$ is unique if present, by periodic continuation. In that case interchange the ordinary $\mA$ output of $p$ at zero with $y(p)_0$, allowing the identity when they agree. Apply this permutation to the actual letter's label.

The choice of labeling depends on a uniformly bounded strict future. With that future fixed, distinct admissible letters give distinct outputs. The resulting map $\enc$ is continuous and commutes with the shift. On $\calP$ it agrees with $y$ by equivariance.
\newpage
\heading{7\quad Recognizing a trigger}
Suppose $x,x'\in X$ give identical outputs. We show that every trigger $t\ge B$ of $x$ is also a trigger of $x'$, with the same state. Put $a=t-G-3J$. The three central runs on $x$ occupy $[a,a+3J)$.

\sub{If a body on the other input meets these runs}
Let $u$ be the trigger for that body. The intersection implies $|u-t|\le 3J+E<G$. If the displacement is at least $D$, the final $D$ sites of the later block's last central $\mB$ run lie inside the earlier block's right $\mA$ guard. The two outputs cannot agree there, by separation. These sites are nonnegative since the later trigger is at least $B$.

If $0<|u-t|<D$, the overlapping words for this displacement in the reversed tags force $D$ opposite modes, again impossible. The overlap is visible because the later block is complete. Thus $u=t$. Different states would give opposite modes in a full data cell, so the states also agree.

\sub{If no body meets these runs}
At the first $D$ sites of $[a,a+J)$ the input $x'$ cannot always use the ordinary $\mA$ labeling, since $x$ uses $\mB$ throughout. Hence there is a site $b\in[a,a+D)$ with a periodic match as in Section~6. Similarly there is such a site $c\in[a+2J,a+2J+D)$.

Neither $(b,b+H]$ nor $(c,c+H]$ contains a trigger of $x'$. Since $c-b<B<H$, every intervening site is also away from triggers. The length-$H$ periodic matches just after $b$ and $c$ overlap in more than $B^2$ sites, hence come from one periodic continuation. Let $p$ be the matching point at $b$. Then $x'$ follows $p$ on $(b,c+H]$ with the appropriate offset.

At every site in $(b,c]$ both the actual letter and the next $H$ letters follow this continuation. Equivariance therefore gives
\[
               \enc(x')[b+1,c+1)=y(p)[1,c-b+1).
\]
The letter at $b$ itself need not match. The displayed interval contains $[a+D,a+2J)$.

If $y(p)$ has the recurrence property from Section~5, a copy of $F$ starts between $a+D$ and $a+D+K$ in the common output. It fits in the first $\mB$ run since $J>K+2D$, contradicting $F\in\mathcal W(\mA^D)$.

Otherwise $y(p)$ has a period $r\le K$. The length-$D$ word starting at $a+D+K$ lies within the first $\mB$ run. It repeats $r\lfloor J/r\rfloor$ sites later, entirely in the middle $\mA$ run since $J-K<r\lfloor J/r\rfloor\le J$. This also violates separation.

Thus the disjoint case is impossible. Reversing the inputs gives equality of the trigger sets from $B$ onwards, with matching states at all those triggers.
\newpage

\heading{8\quad Completion and consequences}
\sub{Backward recovery}
If one input has only finitely many triggers, both do. Beyond some time both tails belong to $\calP$. The equality of their outputs and injectivity of the periodic assignment imply equality of these tails.

Suppose instead that triggers occur arbitrarily late. Choose a common trigger $t\ge B+H$. Starting from the common state $v_t$, read backwards over $[t-H,t)$. Every site there is near a trigger. All block locations and their states are common, so the modes agree. The mode, output and state immediately to the right identify the current letter.

This recovers at least $H$ symbols. At each earlier site $i\ge B$, the next $H$ symbols and the common trigger data determine the labeling, including the possible permutation. They determine the state to the right as well, since $H\ge M$. Continue back to $B$. Taking $t$ arbitrarily large gives equal input tails from $B$ onwards.

In either case equality propagates back to zero since a fixed strict future makes the labeling injective on the possible current letters. This proves Theorem~2.\fin

\sub{An exact extremal formula}
\lead{Corollary 3.} Fix $d\ge2$ and $0\le h<\log d$. Among one-sided subshifts $X$ of entropy $h$ with at most $d$ predecessors per point and $P_n(X)\le P_n(\Sigma_d)$ for all $n$, the largest possible minimum embedding alphabet is
\[
                    \boxed{\displaystyle d+\left\lfloor e^{2h}/d\right\rfloor .}
\]
In particular, the worst case over this whole entropy range is $2d-1$.

\lead{Proof.} Put $r=\lfloor e^{2h}/d\rfloor$. The upper bound follows from Theorem 2 with $N=d+r$, since $0\le r<d$, $e^{2h}<d(r+1)$ and increasing the alphabet preserves the periodic inequalities.

For $r>0$ take the alternating example $Y$ from Section 2 with phase sizes $d,r$ and $L$ large enough for comparison with $\Sigma_d$. Its entropy is $\tfrac12\log(dr)\le h$, and it needs $d+r$ letters. For $r=0$ take $Y$ to consist of the $d$ sequences $a000\ldots$, $0\le a<d$. It has entropy zero and its all-zero point has $d$ predecessors. In both cases it remains to reach the specified entropy without violating the periodic inequalities.

Set $\alpha=h/\log d$. Form $Z$ by allowing arbitrary letters in $\{0,\ldots,d-1\}$ at positions $i$ where
\[
             \lfloor(i+1)\alpha+b\rfloor-\lfloor i\alpha+b\rfloor=1
\]
and forcing zero elsewhere. Take the closure of the union over $0\le b<1$. The shift advances $b$ by $\alpha$ modulo one. Closure adds no finite words. Each length-$n$ pattern of free positions has $\lfloor n\alpha\rfloor$ or $\lceil n\alpha\rceil$ free sites. The $n$ possible breakpoints of $\lfloor j\alpha+b\rfloor$ for $1\le j\le n$ give at most $n+1$ patterns by right continuity. Thus
\[
 d^{\lfloor n\alpha\rfloor}\le|\LL_n(Z)|\le(n+1)d^{\lceil n\alpha\rceil},\qquad h(Z)=h.
\]
For a cycle $C_m$ of length $m$ set $X=Y\sqcup(Z\times C_m)$ using disjoint alphabets. The new component has degree at most $d$ and no periods $n<m$. For $n\ge m$ the total period count is bounded by $|\LL_n(Y)|+n|\LL_n(Z)|=o(d^n)$, uniformly in $m\le n$. Since $P_n(\Sigma_d)\sim d^n$, large $m$ works. The union has entropy $h$ and contains $Y$, proving attainment. The value $r=d-1$ occurs at $h=\tfrac12\log(d(d-1))$.\fin
\clearpage
\heading{9\quad Formal verification and references}
\sub{Scope of the Lean proof}
The development uses Lean and Mathlib 4.37.1. Its nine comparison targets cover Theorems 1 and 2 and Corollary 3. The alphabet in the binary example is $\mathrm{Fin}\,8\times\mathrm{Bool}$, with impossible symbols excluded by the local rule. The general statement ranges over finite discrete alphabets. Forward invariance suffices. In particular the upper bound does not assume surjectivity.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}l@{}}
\toprule
\textbf{Statement} & \textbf{Lean declaration}\\
\midrule
Compact-space binary obstruction & \texttt{OneSided.noBinary}\\
Eight-phase system and binary impossibility & \texttt{OneSided.counterexample}\\
Three-symbol code & \texttt{OneSided.ternary\_embedding}\\
Word entropy as a limit & \texttt{Boyle.entropy\_limit}\\
General embedding below the threshold & \texttt{Boyle.upper}\\
Transitive examples at equality & \texttt{Boyle.sharp}\\
Mixing examples approaching equality & \texttt{Boyle.mixing\_boundary}\\
Exact maximum at each entropy & \texttt{Boyle.extremal}\\
Worst case over the entropy range & \texttt{Boyle.worst\_case}\\
\bottomrule
\end{tabular*}
\end{center}

The periodic tests count points of least positive period. The graph examples are defined by local transition predicates. Transitivity and mixing are proved by joining a prefix to any specified tail, respectively at some or every sufficiently late time. The Lean counting proofs use finite path estimates directly. The text gives equivalent matrix estimates in Section~3. The predicate \texttt{Boyle.Optimal} includes both a universal upper bound and a witness attaining it.

\sub{Reproduction}
With Python 3 and the pinned toolchain, run the following in the ancillary directory.
\begin{verbatim}
lake exe cache get
lake env python3 verify.py
\end{verbatim}
The script verifies source digests, rebuilds 37 proof modules, audits the nine theorems and replays their exported proofs. The separate Palomar project uses \texttt{Challenge.lean} for the comparison statements. Only those stubs contain \texttt{sorry}. The proofs use propositional extensionality, classical choice and quotient soundness.

\sub{References}
{\small
\source{1}{M. Boyle, \href{https://terpconnect.umd.edu/~mboyle/papers/openfinalsub3nov2007.pdf}{\emph{Open problems in symbolic dynamics}}, in \emph{Geometric and Probabilistic Structures in Dynamics}, Contemporary Mathematics \textbf{469} (2008), 69--118, Section~20, Question~20.2.}
\source{2}{C. Reutenauer, notes for \href{https://www.mathtube.org/sites/default/files/lecture-notes/Open2.pdf}{\emph{Open Problems Session 2}}, Automata Theory and Symbolic Dynamics, June 2013, p.~2, item~6 (M. Boyle).}
\source{3}{W. Krieger, \href{https://doi.org/10.1017/S0143385700001516}{\emph{On the subsystems of topological Markov chains}}, Ergodic Theory and Dynamical Systems \textbf{2} (1982), 195--202, Lemma~2 and Theorem~3.}
\source{4}{M. Boyle, \href{https://math.umd.edu/~mboyle/papers/ima1992.pdf\#page=36}{\emph{Symbolic dynamics and matrices}}, IMA Volumes in Mathematics and its Applications \textbf{50} (1993), 1--38, discussion of one-sided embeddings.}
}
\end{document}